\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=30mm,bottom=28mm,headheight=16pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{162C40}
\definecolor{teal}{HTML}{125E64}
\hypersetup{colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal,
 pdftitle={Equality in the restricted sumset bound below the least prime divisor},
 pdfsubject={A corrected inverse theorem in finite abelian groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rS}[2]{\Sigma_{#1}(#2)}
\newcommand{\cD}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\def\ps@preprint{\def\@oddhead{\small\sffamily\color{teal}ADDITIVE COMBINATORICS\hfill\color{ink}RESTRICTED SUMSETS}
\def\@oddfoot{\small\sffamily\color{ink}Preprint\hfill\thepage}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Equality in the restricted sumset bound\\[4pt]
below the least prime divisor\par}
\vspace{9pt}
{\small\sffamily A corrected inverse theorem for finite abelian groups\par}
\vspace{5pt}
{\small 27 December 2026 \quad$\cdot$\quad AI-generated preprint \quad$\cdot$\quad Not peer reviewed\par}
\end{center}
\begin{abstract}
Let \(X\) be an \(n\)-element subset of a finite abelian group \(G\), and
let \(p\) be the least prime divisor of \(|G|\). Suppose \(3\le h\le n-3\) and
\(h(n-h)+1<p\). We prove that if the sums of \(h\) distinct elements
of \(X\) take exactly \(h(n-h)+1\) values, then \(X\) is an arithmetic
progression or an affine copy of one of Romman's two counterexamples.
Up to replacing \(h\) by \(n-h\), both exceptions require \(h=3\).
For \(p=11\) the model consists of zero and the nonzero squares
modulo \(11\). For \(p=17\) it consists of the nonzero squares
modulo \(17\). Each model can occur in any coset of any subgroup
of order \(p\). We prove exhaustiveness by
separating two coefficient vectors on exterior powers and using the
Frobenius map to rule out collisions in prime quotients. We also count
all equality sets. For every factorization \(p-2=ht\) into positive
integers, we classify and count the largest subsets of \(\F_p\)
avoiding a zero sum of \(h\) distinct elements. The Lean formalization
covers both counts and the classification, including the two-summand case.
\end{abstract}

\section{The inverse problem}
Write \(\rS hX=\{\sum_{x\in I}x:I\subseteq X,\ |I|=h\}\).
Throughout, \(G\) is a nontrivial finite abelian group written additively,
\(X\subseteq G\), \(0\le h\le |X|\), and \(p=p(G)\) is the least prime divisor of \(|G|\).
Set
\[
 n=|X|,\qquad k=\min(h,n-h),\qquad l=n-k,\qquad W=kl .
\]
The Dias da Silva--Hamidoune bound in prime order \cite{DH} and its
extension by Du and Pan \cite{DP} give
\(\lvert\rS hX\rvert\ge\min(p,W+1)\).
By summing the complementary elements we have
\(\rS{n-h}X=\sum_{x\in X}x-\rS hX\).
We may therefore study \(k\) summands throughout.

For \(r\) an odd prime, let \(Q_r\) be the nonzero squares in
\(\F_r\). Put \(B_{11}=\{0\}\cup Q_{11}\) and \(B_{17}=Q_{17}\).
For a scalar \(a\) and a set \(S\subseteq\F_r\), write
\(aS=\{as:s\in S\}\). An affine copy of \(B_r\) in \(G\) is a set \(a+\iota(B_r)\) for
an injective homomorphism \(\iota:(\F_r,+)\to G\).

\begin{theorem}\label{thm:main}
Suppose \(3\le k\le l\) and \(p>W+1\). Then
\(\lvert\rS hX\rvert=W+1\) if and only if one of the following holds.
\begin{enumerate}
\item \(X=\{a+id:0\le i<n\}\) for some \(a,d\in G\), \(d\ne0\).
\item \((p,k,l)=(11,3,3)\) and \(X\) is an affine copy of \(B_{11}\).
\item \((p,k,l)=(17,3,5)\) and \(X\) is an affine copy of \(B_{17}\).
\end{enumerate}
\end{theorem}

In particular, there are no exceptions for \(4\le h\le n-4\).
The last case of the theorem allows \(h=3\) and \(h=5\).
In both exceptional cases \(W+1=p-1\). Thus requiring \(p>W+2\)
removes both exceptions. The hypothesis \(p>W+1\) is strict.
The boundary \(p=W+1\) is the separate problem D.85 in \cite{Menu}.

\begin{cor}[Corrected form of Bajnok's Conjecture 7]\label{cor:full}
Suppose \(2\le h\le n-2\) and \(p>h(n-h)+1\). Then
\(\lvert\rS hX\rvert=h(n-h)+1\) if and only if \(X\) satisfies
one of the three alternatives in Theorem~\ref{thm:main} or
\[
  n=4,\qquad h=2,\qquad X=\{a,a+u,a+v,a+u+v\}
  \quad(a,u,v\in G).
\]
\end{cor}

\paragraph{Prior work.}
Bajnok's Conjecture 7 \cite[p.~6 of the preprint]{Baj} predicts just
progressions in the range of Theorem~\ref{thm:main}. See also
Conjecture D.82 and Problem D.84 of \cite{Menu}. For \(k=2\), K\'arolyi
\cite[Theorems 7 and 8]{Kar} proved the progression conclusion for
\(n\ge5\). For \(n=4\) equality means that two disjoint pairs have
equal sums, which gives the familiar parallelogram.
Appendix~\ref{sec:pairs} gives a proof of these known cases within
the same argument.

Romman \cite{Rom} disproved the conjecture with the two sets above
and classified all eight-element extremizers for three summands in
\(\F_{17}\). Xiao and Li \cite[Examples 2.5 and 3.7]{XL} studied zero
sums of distinct squares at these primes. Zhang and Yang
\cite[Tables 1 and 2]{ZY} list the six-element set \(B_{11}\)
and its triple sums.
Our question is whether any other parameters or embeddings occur.
Cavalcante \cite{Cav} studies the complementary strict range
\(n\le p<W+1\).

\paragraph{Why the threshold matters.}
For fixed \(k\ge3\), several classical results already give the
progression conclusion for \(p>C(k)n\). Suppose
\(\lvert\rS kX\rvert=W+1\) and fix \(k-2\) points.
Pair sums of distinct remaining points translate into \(\rS kX\).
Counting pairs meeting the fixed set and diagonal pairs separately
gives
\[
 |X+X|\le W+1+(k-2)n+n<(2k-1)n .
\]
By Green and Ruzsa \cite[Theorem 1.1]{GR}, \(X\) lies in a coset
progression of rank \(O_k(1)\) and size \(O_k(n)\).
After translation we can symmetrize each coordinate interval,
increasing the size by at most a factor of two per coordinate.
Tao and Vu \cite[Corollary 1.18]{TV} then give a containing symmetric
\(k\)-proper coset progression of size at most \(C(k)n\).
If \(p>C(k)n\), its subgroup part is trivial. Uniqueness of the
coordinates in the \(k\)-fold dilate allows us to encode the coordinates
as integers in a sufficiently large base, preserving in both directions
all equalities of sums of the same length at most \(k\).
Nathanson's integer theorem \cite[Theorem 2]{Nat} gives a progression,
and the two-term relations between consecutive triples pull back to \(G\).
This argument does not give the required constant.
Theorem~\ref{thm:main} reaches the exact threshold \(p=k(n-k)+2\)
at which both exceptional patterns occur.

\paragraph{Method.}
We use the idea of recovering a set from its first two symmetric
coefficients, as in K\'arolyi \cite{Kar} and the exterior-algebra
approach of Paulin \cite[Section 6.2]{Pau} and K\'arolyi and Paulin
\cite[Section 3]{KP} for two summands. In higher exterior degree,
recovery requires a uniform rank calculation. We reduce it to detecting
a signed sum of hooks modulo a one-box raising operator.
A translation-invariant polynomial supplies a functional for every
large degree. Nine small calculations reduce the remaining rank
question to precisely the two primes in the theorem.
To pass to \(G\) we use the same graded operator with repeated roots.
Equality forces its Frobenius power to have a polynomial expression
of degree at most \(W\). Three matrix entries, together with a
lowering operator, force this expression to have degree at most one.
The resulting projection is injective even on the set of sums.

\paragraph{Scope of the literature comparison.}
K\'arolyi's manuscript \emph{Structural results for set addition via
derivations on tensor spaces and Grassmannians} is listed as
reference 18 in \cite{KP} and reference 8 in \cite[pp.~80--81]{Lie}.
We have been unable to obtain it for comparison. Our contribution
here is a proof of exhaustiveness in the strict range, including
rigidity of the lifts to general groups.

\section{Two columns determine the roots}\label{sec:field}
Fix a prime \(q>W+1\), and work over an algebraic closure \(K\) of
\(\F_q\). Recall that \(n=k+l\), \(2\le k\le l\). For an endomorphism
\(M\) of an \(n\)-dimensional space \(V\), let \(\rho(M)\) act on
\(\bigwedge^k V\) by applying \(M\) to one factor at a time and summing.
Actions on distinct tensor positions commute, so
\[
 [\rho(M),\rho(N)]=\rho([M,N]),\qquad [M,N]=MN-NM .
\]
In particular this action differs from the multiplicative exterior
power of a matrix.

\subsection{The degree filtration}
Given a monic polynomial
\(P(z)=z^n-\sum_{d=1}^n c_d z^{n-d}\), use the basis
\(e_i=z^i\), \(0\le i<n\), of \(K[z]/(P)\).
Write \(E_{ij}e_r=\ind_{j=r}e_i\), let \(Je_i=e_{i+1}\) with an
out-of-range vector interpreted as zero, and put
\[
 L_d=E_{n-d,n-1},\qquad M=J+\sum_{d=1}^n c_d L_d,\qquad
 A=\rho(J),\qquad Z=\rho(M).
\]
Thus \(M\) is multiplication by \(z\). Grade the ordered wedge
\(e_I=e_{i_1}\wedge\cdots\wedge e_{i_k}\), \(i_1<\dots<i_k\),
by \(\sum i_j-\binom k2\). The lowest vector \(v=e_{(0,\dots,k-1)}\)
has degree 0 and the highest \(e_{(l,\dots,l+k-1)}\) has degree \(W\).
The degree shifts of \(A,\rho(L_d)\) are \(1,1-d\), respectively.

Let \(Fe_i=i(n-i)e_{i-1}\), \(B=\rho(F)\), \(H=[A,B]\).
The diagonal entries of \([J,F]\) are \(2i-n+1\), whence \(H\)
acts in degree \(j\) by \(2j-W\). Since \(Bv=0\), commuting \(B\)
past \(A\) gives
\begin{equation}\label{eq:string}
 BA^jv=j(W-j+1)A^{j-1}v \qquad (1\le j\le W).
\end{equation}
All these coefficients are nonzero. Consequently \(A^jv\ne0\)
for \(0\le j\le W\). It is the leading component of \(Z^jv\).
This proves the following fact even when \(P\) has multiple roots.

\begin{lemma}\label{lem:bound}
Every nonzero polynomial annihilating \(Z\) has degree at least \(W+1\).
\end{lemma}

When \(P\) has distinct roots \(X\), \(M\) is diagonalizable and
\(Z\) has an eigenbasis indexed by \(k\)-subsets of \(X\). Its distinct
eigenvalues are exactly \(\rS kX\). If there are \(W+1\) of them, the
polynomial
\[
 f(z)=\prod_{u\in\rS kX}(z-u)
     =z^{W+1}+\sum_{d=1}^{W+1} b_d z^{W+1-d}
\]
annihilates \(Z\).

\subsection{Recovery by comparison}
Define a linear map on endomorphisms of \(V\) by
\[
 \cD(N)=\sum_{j=0}^{W} A^j\rho(N) A^{W-j}v .
\]
In the degree \(W+1-d\) part of \(f(Z)v=0\), for \(1\le d\le n\),
the terms involving new coefficients are precisely
\begin{equation}\label{eq:columns}
 b_d A^{W+1-d}v+c_d\cD(L_d).
\end{equation}
Indeed put \(b_0=1\). In \(b_r Z^{W+1-r}v\) a word with replacements
\(L_{i_1},\ldots,L_{i_t}\) loses degree \(r+\sum i_j\) from \(W+1\).
If the loss is \(d\), an index \(d\) can occur only by itself.
Summing over all positions of the one replacement gives the second
column without commuting any of the letters.

\begin{lemma}\label{lem:recover}
Suppose \(A^{W+1-d}v\) and \(\cD(L_d)\) are independent for
\(3\le d\le n\). If \(X\subseteq\F_q\) has size \(n\) and
\(\lvert\rS kX\rvert=W+1\), then \(X\) is an arithmetic progression.
\end{lemma}
\begin{proof}
Use \(P(z)=\prod_{x\in X}(z-x)\). In \(K\), let
\[
 \mu=\frac1n\sum_{x\in X}x,\qquad
 \delta^2=\frac{12}{n(n^2-1)}\sum_{x\in X}(x-\mu)^2 .
\]
Here \(W+1-n=(k-1)(l-1)\), so \(q>n+1\). The \(n\) model roots
\(\mu+(i-(n-1)/2)\delta\), \(0\le i<n\), have the same first and
second power sums as \(X\), by summing the first two powers of \(i\).
Thus their polynomial has the same \(c_1,c_2\).

For the model use the monic polynomial with the \(W+1\) roots
\(k\mu+(j-W/2)\delta\), \(0\le j\le W\), counted with multiplicity.
If \(\delta\ne0\) these are exactly the restricted sums. In fact the
tuple \((0,\ldots,k-1)\) can be moved to \((l,\ldots,l+k-1)\),
one step at a time from the rightmost entry to the leftmost. This
attains every integer index sum between the extremes. If \(\delta=0\),
the basis \((z-\mu)^i\) gives the model operator \(k\mu I+A\),
annihilated by \((z-k\mu)^{W+1}\). Thus both models give an
annihilator of the required degree.

At \(d=1,2\), comparison determines \(b_d\) since the first column
is nonzero. At each subsequent \(d\le n\), the terms of smaller index
agree, and independence in \eqref{eq:columns} forces both new
coefficients to agree. The two root polynomials coincide. Distinctness
now rules out \(\delta=0\), and the difference of consecutive roots
belongs to \(\F_q\).
\end{proof}

\section{Detecting the second column}\label{sec:detect}
Assume \(3\le k\le l\) in this section and the next.
Set \(s=d-1\), so \(2\le s\le n-1\). Write \(w=A^Wv\) and
\(U=\rho(F^s)\). In particular \(U\) moves a single index by \(s\)
steps. Taking the \(s\)-th power of \(B\) would give a different
operator.

\begin{lemma}\label{lem:detect}
If a linear functional \(D\) on the exterior space satisfies \(DB=0\)
and \(D(Uw)\ne0\), then the columns in \eqref{eq:columns} are independent.
\end{lemma}
\begin{proof}
First, for every \(N\),
\[
 \cD([J,N])=[A^{W+1},\rho(N)]v=0 .
\]
Indeed the sum telescopes and \(A^{W+1}=0\).
Since \([J,E_{i-s,i+1}]=E_{i+1-s,i+1}-E_{i-s,i}\)
for \(s\le i\le n-2\), the matrix units on the \(s\)-th upper
diagonal all have the same image under \(\cD\).
Thus \(\cD(F^s)\) is a scalar multiple of \(\cD(L_d)\).

Here is a useful telescoping calculation. Set
\(t_j=D(A^j U A^{W-j}v)\) for \(0\le j\le W\) and \(t_{W+1}=0\).
We have \(BU=UB\), \([H,U]=-2sU\), and \([H,A]=2A\). Expand
\(D(A^{j+1}BUA^{W-j}v)\) in two ways. Moving \(B\) to the right
and using \eqref{eq:string} gives \((W-j)(j+1)t_{j+1}\), also at
\(j=W\) by \(Bv=0\). Moving it to the left uses
\[
 A^{j+1}B=BA^{j+1}+(j+1)A^j(H+jI).
\]
The argument of \(H\) has weight \(W-2j-2s\), and \(D\) kills
the term starting with \(B\). Cancelling \(j+1\) gives
\((W-j)t_{j+1}=(W-2s-j)t_j\). Consequently
\begin{align*}
 (2s+1)D(\cD(F^s))
 &=\sum_{j=0}^W\big((W+1-j)t_j-(W-j)t_{j+1}\big)\\
 &=(W+1)D(Uw)\ne0 .
\end{align*}
This proves \(D(\cD(L_d))\ne0\) without any prior division by
\(2s+1\). On the other hand \(A^{W-s}v\) is a nonzero vector in
\(\im B\), by \eqref{eq:string} with \(j=W-s+1\).
\end{proof}

If \(2s+1=0\) in \(K\), the displayed identity shows that no
functional meeting the criterion can exist. The direct minors in
Section~\ref{sec:rank} bypass the criterion in the remaining cases.

\subsection{Restriction to a smaller rectangle}
Use the reversed basis \(b_j=F^je_{n-1}\) of \(V\), \(0\le j<n\).
The nonzero factors \(i(n-i)\) make this a basis. In it \(B\) increases
one wedge index by one and sums all legal results, while \(w\) is a
nonzero multiple of \(b_0\wedge\cdots\wedge b_{k-1}\).
Call the sum of the new indices minus \(\binom k2\) the deficit.
An increasing tuple corresponds to the partition obtained by
reversing the list \(i_j-(j-1)\). These are precisely the partitions
inside a \(k\) by \(l\) rectangle. Deficit is size, and \(B\) adds one
box in all possible ways.

In these coordinates \(Uw\) is a nonzero scalar times the vector
\begin{equation}\label{eq:hook}
 P_s=\sum_{0\le j<s}(-1)^j [(s-j,1^j)],
\end{equation}
where terms outside the rectangle are omitted.
Moving the index \(k-1-j\) by \(s\) must take it past the last \(j\)
indices to avoid a collision. Reordering gives the sign in
\eqref{eq:hook}. For \(a\le k\) and \(b\le l\), discard the partitions
outside the \(a\) by \(b\) rectangle. The projection commutes with adding
a box, since a partition outside cannot return. It also preserves the
description \eqref{eq:hook}. We may therefore construct \(D\) on the
smaller rectangle in deficit \(s\), extend it by zero on all other
deficits and compose with the projection.

\section{Separation in every characteristic above the bound}\label{sec:rank}

\subsection{A uniform functional for \texorpdfstring{\(s\ge8\)}{s at least 8}}
Choose
\[
 a=\min\{k,\lfloor(s+1)/2\rfloor\},\qquad b=s+1-a,\qquad t=a-1 .
\]
Then \(3\le a\le b\) and \(b\le l\). Indeed, if \(a=k\) use
\(s+1\le k+l\), and otherwise \(b=\lceil(s+1)/2\rceil\le l\).
In the \(a\) by \(b\) rectangle only \(j=a-1\) survives in
\eqref{eq:hook}, because \(s-j\le b\) and \(j<a\).
Its tuple is \((1,2,\dots,t,s)\).

We use variables \(z_1,\ldots,z_t,y\), in that order. Write them
collectively as \(u_1,\ldots,u_a\). For a homogeneous alternating polynomial
\(P\) of degree \(\binom a2+s\), let \([I]\) denote the vector
indexed by an increasing tuple \(I\) in the reversed basis. Define
\begin{equation}\label{eq:func}
 D([I])=\left(\prod_{i\in I}i!\right)
       [u_1^{i_1}\cdots u_a^{i_a}]\,P
\end{equation}
on the smaller tuple space. Suppose \(P\) is invariant under
simultaneous translation and has individual degrees at most \(s\).
Then \(D\) kills the one-box operator. Indeed
\(\sum_j\partial_{u_j}P=0\). Extract the coefficient of a tuple one
level lower and multiply by its product of factorials. The \(j\)-th
derivative contributes exactly the weight in \eqref{eq:func} for
raising entry \(j\) by one. Collisions give zero by alternation, and
indices exceeding \(s=a+b-1\) give zero by the degree bound.
The factorials in \eqref{eq:func} are units since \(s<q\).

\begin{lemma}\label{lem:large}
For \(s\ge8\) such a homogeneous \(P\) exists with
\([z_1 z_2^2\cdots z_t^t y^s]P\ne0\).
\end{lemma}
\begin{proof}
Group the labels \(1,\ldots,t\) into consecutive pairs, starting
from the right. If \(t\) is odd, label 1 remains unpaired.
Let \(I\) be the set of smaller labels of the pairs, and set
\[
 R=\prod_{i\in I}(z_i-z_{i+1})^{2i+1},\qquad
 T=
 \begin{cases}
 (y-z_1)^4(y-z_2)^{s-4},&t\text{ even},\\
 (y-z_1)^{s-2}(y-z_2)(y-z_3)(z_2-z_1),&t\text{ odd}.
 \end{cases}
\]
Take the signed sum of \(RT\) over all permutations of the \(a\)
variables to form \(P\), without dividing by \(a!\). All factors
are differences. Each exponent \(2i+1\) is the sum of the labels
of a pair, and the extra factor \(z_2-z_1\) accounts for the
unpaired label in the odd case. Thus \(P\) is homogeneous of the
specified degree.

Before alternation \(y\) has degree \(s\). The degrees of the first
two other variables are bounded by \(7,s-1\) in the even case, and
those of the first three by \(s-1,7,6\) in the odd case.
The remaining degrees are at most \(2t-1<s\).
Only permutations fixing \(y\) can contribute to our coefficient.
Each factor involving \(y\) must supply its leading term.
In the odd case the unpaired variable must receive exponent 1
from \(z_2-z_1\), since every requested exponent is positive.

Now read the pairs in increasing order. At the pair \((i,i+1)\)
the available exponents are \(i,i+1,\ldots,t\), of which only
\(i,i+1\) sum to \(2i+1\). Thus the contributing permutations
are exactly the independent swaps within pairs. Each swap changes
both the permutation sign and the sign of the binomial term. The
coefficient is consequently
\[
 (-1)^{t\bmod 2}
 \prod_{i\in I}\left(2(-1)^{i+1}\binom{2i+1}{i}\right).
\]
It is nonzero because \(2i+1<s<q\) for every pair.
\end{proof}

\subsection{Seven small functionals}
For \(2\le s\le7\), Table~\ref{tab:dual} supplies functionals whenever the
listed rectangle fits inside the original one. In each row order the
increasing \(a\)-tuples from \(\{0,\ldots,a+b-1\}\) of sum
\(\binom a2+s\) lexicographically. The entries of \(D\) are given in
that order. To verify the table, take each tuple of sum one less,
increase each index in turn by one, and add the entries for the legal
outputs. These sums are all zero. For example, the two tuples in the
first row are \(014,023\), both successors of \(013\).
The last column is the alternating hook sum \eqref{eq:hook}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}c r l r@{}}
\toprule
\(a,b\)&\(s\)& Values of \(D\)&\(D(P_s)\)\\
\midrule
\(3,3\)&2&\((-1,1)\)&\(-2\)\\
\(3,3\)&3&\((1,-1,1)\)&3\\
\(3,4\)&4&\((1,-1,1,0)\)&2\\
\(3,5\)&5&\((-2,2,-1,-1,1)\)&\(-5\)\\
\(3,5\)&6&\((0,-1,2,1,-1,1)\)&1\\
\(3,7\)&7&\((3,-3,2,-1,1,-1,1,0)\)&7\\
\(4,5\)&7&\((4,-5,-4,1,5,-3,3,-3,3)\)&\(-7\)\\
\bottomrule
\end{tabular}
\caption{Functionals annihilating all one-box images of size \(s-1\).}
\label{tab:dual}
\end{table}

If \(l\ge7\), the first six rows suffice. For \(3\le k\le l\le6\),
crossing out the covered values of \(2\le s\le\min(7,k+l-1)\)
leaves precisely the nine rows of Table~\ref{tab:minors}.

\subsection{Two coordinates suffice for each remaining test}
We give explicit minors so the characteristic calculation can be
checked without constructing the full exterior matrices.
For an ordered list \(I=(i_1,\ldots,i_k)\) of nonnegative integers set
\[
 \V_m(I)=m!\,\frac{\prod_{u<v}(i_v-i_u)}{\prod_{u=1}^k i_u!}.
\]
Let \(I[r+d]\) replace the entry \(r\) by \(r+d\) in its original
position, with no sorting. For an increasing \(I\) of degree \(W-s\),
the two coordinates in \eqref{eq:columns}, in the original basis, are
\begin{equation}\label{eq:minor}
 x_I=\V_{W-s}(I),\qquad
 y_I=\sum_{\substack{r\in I\\r\ge n-d}}\V_{W+1}(I[r+d]),
 \qquad d=s+1 .
\end{equation}

\begin{proof}[Proof of \eqref{eq:minor}]
Calculate over the rationals with \(\epsilon^2=0\).
The exponential of \(J+\epsilon L_d\) is a finite sum, since a path
can wrap at most once. Its entry in row \(r\), column \(j\), is
\[
 \frac{\ind_{r\ge j}}{(r-j)!}
 +\epsilon\,\frac{\ind_{r\ge n-d}}{(r-j+d)!},
\]
where \(1/(m!)\) denotes zero for \(m<0\). The second path goes
to \(n-1\), wraps to \(n-d\) and ends at \(r\).
The multiplicative exterior power of this exponential equals
\(\exp(A+\epsilon\rho(L_d))\), by exponentiating the commuting
position operators on the tensor space. Take its minor with rows \(I\)
and columns \(0,\ldots,k-1\). Constant terms have path length
\(W-s\) and first-order terms have length \(W-s+d=W+1\).
Multiplying by the respective factorials gives \(x_I,y_I\).
For the linear term choose exactly one row to replace. In either
determinant, multiplication by the factorial of each row index turns
the columns into monic falling factorials, yielding \eqref{eq:minor}.
These integer matrix entries can now be reduced modulo \(q\).
The order matters. A replaced index can reach 11 at \((k,l,s)=(3,3,5)\)
even when \(q=11\), so individual denominators need not be units.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ccc rr r r@{}}
\toprule
\((k,l,s)\)&\(I\)&\(J\)&\((x_I,y_I)\)&\((x_J,y_J)\)&
\(\Delta_{IJ}\)&\(R\)\\
\midrule
\(3,3,4\)&125&035&\((6,0)\)&\((5,-55)\)&\(-330\)&11\\
\(3,3,5\)&034&025&\((2,170)\)&\((3,171)\)&\(-168\)&1\\
\(3,4,5\)&136&046&\((35,1001)\)&\((14,-364)\)&\(-26754\)&1\\
\(3,4,6\)&234&126&\((5,1079)\)&\((10,2354)\)&980&1\\
\(3,5,7\)&245&236&\((42,35700)\)&\((56,49232)\)&68544&17\\
\(3,6,7\)&248&158&\((990,947682)\)&\((693,659889)\)&\(-3453516\)&1\\
\(4,4,5\)&1457&1367&\((1188,141984)\)&\((1320,138720)\)&\(-22619520\)&1\\
\(4,4,6\)&0457&0367&\((210,60452)\)&\((252,75208)\)&559776&1\\
\(4,4,7\)&1257&0267&\((216,-421056)\)&\((84,-172992)\)&\(-1997568\)&1\\
\bottomrule
\end{tabular}
\caption{One minor \(\Delta_{IJ}=x_I y_J-y_I x_J\) per residual case.
\(R\) is its absolute value after removing all prime factors at most
\(W+1\), with multiplicities. Digits in \(I,J\) are individual indices.}
\label{tab:minors}
\end{table}

In row 1 of Table~\ref{tab:minors}, \(I=125\) and \(d=5\). The three
row replacements give \(252-288+36=0\).
In every row one can check \(R\mid\Delta_{IJ}\) and
\(\lvert\Delta_{IJ}\rvert\mid ((W+1)!)^3 R\) directly.
The first minor vanishes in the permissible characteristic \(11\)
and the fifth in characteristic \(17\). All other entries in the last
column are 1. Lemmas~\ref{lem:recover} and \ref{lem:detect} now give
the progression conclusion except at \((q,k,l)=(11,3,3),(17,3,5)\).
We deal with those entire parameter triples directly.

\subsection{Two finite classifications}\label{sec:finite}
For convenience write
\[
 E_{11}=\{0,1,2,4,5,7\}=2B_{11}+5,\qquad
 E_{17}=\{0,1,2,4,10,12,13,14\}=3B_{17}+7 .
\]
In each case \(W+1=q-1\). A triple sumset of this size misses one
residue \(c\). Translation by \(-c/3\) makes the missing residue zero.
Conversely, the product of the linear factors at the distinct sums
annihilates the diagonalizable operator \(Z\). Lemma~\ref{lem:bound}
therefore gives at least \(q-1\) sums, so missing zero forces equality.
For each \(q\) the sets missing zero are precisely the dilates of
\(C_n=\{2i-(n-1):0\le i<n\}\) and of \(B_q\). The following complete
Python calculation checks this assertion. It tests each \(n\)-subset
once and considers every triple of distinct elements.
\begin{small}
\begin{verbatim}
from itertools import combinations as choose
for q, n in [(11, 6), (17, 8)]:
    B = {x*x % q for x in range(1, q)}
    if q == 11:
        B.add(0)
    C = {2*i - (n-1) for i in range(n)}
    def dilates(S):
        return {tuple(sorted(a*x % q for x in S)) for a in range(1, q)}
    T = {X for X in choose(range(q), n)
         if all(sum(U) % q for U in choose(X, 3))}
    assert T == dilates(B) | dilates(C)
    assert dilates(B).isdisjoint(dilates(C))
\end{verbatim}
\end{small}
Translation gives the counts below.
\[
\begin{array}{ccrrrrr}
\toprule
q&n&\text{all sets}&\text{missing zero}&
\text{progressions}&\text{other extremizers}&\text{total equality}\\
\midrule
11&6&462&5+2&55&22&77\\
17&8&24310&8+2&136&34&170\\
\bottomrule
\end{array}
\]
Each translate of a normalized set has a different missing sum, and
the missing sum determines the normalizing translation. The second
row is also the classification of \cite{Rom}. This proves
Theorem~\ref{thm:main} for groups of prime order.

\section{Rigidity in a prime quotient}\label{sec:projection}

Return to \(2\le k\le l\) and \(p>W+1\).
We prove the strict-range lower bound along with a stronger assertion
when equality holds. The latter will let us recover the labels of all
the points of \(X\) from a projection to a prime field.

Translate a member of \(X\) to zero and replace \(G\) temporarily by
\(G_0=\langle X-X\rangle\). Keep \(p\) as the least prime divisor of
the \emph{original} group order. Choose any surjection
\(\pi:G_0\to\F_q\) onto a group of prime order. Such a quotient exists
by taking a maximal proper subgroup. Then \(q\ge p\), and \(\pi(X)\)
has at least two elements. Write \(Y=\rS kX\).

\begin{prop}\label{prop:projection}
We have \(|Y|\ge W+1\). If \(l\ge3\) and \(|Y|=W+1\), then
\(\pi\) is injective on both \(Y\) and \(X\).
\end{prop}

\subsection{One multiplicity for each projected sum}
For the lower bound use induction on \(n\) in the original group \(G\),
allowing any number of summands from \(0\) to \(n\) in the strict range.
The cases \(k=0,1\) are immediate, including their complements.
Assume the bound for all smaller sets.
Write \(n_a=|X\cap\pi^{-1}(a)|\). For a vector of integers
\(0\le j_a\le n_a\), \(\sum_a j_a=k\), define
\[
 r(j)=\sum_a j_a a,\qquad w(j)=\sum_a j_a(n_a-j_a),\qquad
 d_r=1+\max_{r(j)=r} w(j)\quad(r\in\pi(Y)).
\]
Set \(d_r=0\) for \(r\notin\pi(Y)\). Then \(d_r\le W+1<p\)
since \(w(j)\le(\sum j_a)(\sum(n_a-j_a))\).

\begin{lemma}\label{lem:multiplicity}
For each \(r\in\pi(Y)\), \(|Y\cap\pi^{-1}(r)|\ge d_r\).
Moreover the polynomial
\[
 f(z)=\prod_{r\in\pi(Y)}(z-r)^{d_r}
\]
annihilates \(Z=\rho(M)\) for multiplication by \(z\) modulo
\(P(z)=\prod_{a\in\pi(X)}(z-a)^{n_a}\) over \(\F_q\).
\end{lemma}
\begin{proof}
Fix \(j\). Each nonempty fiber has fewer than \(n\) elements because
\(\pi(X)\) has at least two elements. Since
\(1+j_a(n_a-j_a)\le W+1<p\), induction applied to this fiber as a
subset of \(G\) gives at least \(1+j_a(n_a-j_a)\) distinct
\(j_a\)-term sums. Empty and full selections give singletons.

For clarity, the ordinary sumset bound used to add the fibers is
\(|C+D|\ge\min(p,|C|+|D|-1)\) for nonempty subsets of any
subgroup of the original group. To see this, suppose \(|C+D|<p\)
and induct on \(|D|\), the singleton case being immediate. If some
\(D+t\) meets \(C\) without being contained in it, replace the pair
by \(C\cup(D+t),C\cap(D+t)\). Their sizes have the same sum,
the second is smaller, and their sumset lies in \(C+D+t\).
Otherwise \(D+c-d\subseteq C\) for every \(c\in C,d\in D\),
so \(C\) is invariant under \(\langle D-D\rangle\), impossible
for \(|D|\ge2\). Adding the selected sumsets now gives at least
\(1+w(j)\) distinct sums over \(r(j)\). We take the maximum among
vectors projecting to the same \(r\), since different vectors may
produce overlapping sums.

For the second assertion use the Chinese remainder decomposition of
\(\F_q[z]/(P)\). On the block at \(a\), multiplication by \(z\)
has the form \(aI+J_a\), where \(J_a\) shifts the basis of powers
of \(z-a\) by one. Decompose the exterior space according to the
number \(j_a\) of factors taken from each block. On the component
indexed by \(j\), \(Z-r(j)I\) raises the sum of the local indices
by one. The difference between the largest and smallest such sums
is \(w(j)\). Thus the exponent \(1+w(j)\) suffices on this
component, and the same maximum defining \(d_r\) suffices on their
direct sum.
\end{proof}

Lemmas~\ref{lem:bound} and \ref{lem:multiplicity} give
\begin{equation}\label{eq:squeeze}
 |Y|\ \ge\ \deg f=\sum_{r\in\pi(Y)}d_r\ \ge\ W+1 .
\end{equation}
This closes the induction. Henceforth suppose \(l\ge3\) and
\(|Y|=W+1\), so both inequalities are equalities.

\subsection{A one-position operator and the Frobenius map}
\begin{lemma}\label{lem:one}
Let \(g\in\F_q[z]\) have degree at most \(W\). If
\(g(Z)=\rho(N)\) for some endomorphism \(N\) of the underlying
\(n\)-dimensional space, then \(g\) has degree at most one.
\end{lemma}
\begin{proof}
Suppose \(g\) has degree \(r\ge2\) and leading coefficient \(c\).
In the original monomial basis, write \([u,v']\) for the wedge
formed by adding \(u,v'\) to the last two indices of
\((0,\ldots,k-1)\), where \(0\le u\le v'\le l\).
Thus \([0,0]=v\) and \([0,1]=Av=Zv\).
The coefficient of \([1,2]\) in \(A^3v\) is 2. In \(A^4v\) the
coefficients of \([1,3]\) and \([2,2]\) are 3 and 2, respectively.
Indeed, only the last two indices can move. For \([1,j]\) the
penultimate index can move after any of the \(j\) moves of the last
index. The only predecessor of \([2,2]\) is \([1,2]\).

For \(r=2,3\), the component of \(g(Z)Av\) of degree \(r+1\)
is \(cA^{r+1}v\). Its coefficient at \([1,r]\) is nonzero.
But the index sets of \([0,1]\) and \([1,r]\) differ by two
replacements, and \(\rho(N)\) can replace at most one index.

For \(r\ge4\) apply \(B^{r-4}\) to \(g(Z)v\). Only its leading
term \(cA^rv\) can contribute in degree 4. By \eqref{eq:string}
the degree-four component after lowering is a nonzero multiple of
\(A^4v\), so its coefficient at \([2,2]\) is nonzero.
On the other hand \(Bv=0\) gives
\[
    B\rho(N)v=[B,\rho(N)]v=\rho([F,N])v .
\]
Iterating shows that \(B^{r-4}\rho(N)v\) is still the result of a
single-position operator applied to \(v\), and hence has zero
coefficient at \([2,2]\). This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:projection}]
Let \(g\) be the remainder of \(z^q\) modulo \(f\). By
\eqref{eq:squeeze} its degree is at most \(W\), and
\[
                 g(Z)=Z^q=\rho(M^q).
\]
For the last equality expand on the tensor power. The position
operators commute, so in characteristic \(q\) the \(q\)-th power of
their sum is the sum of their \(q\)-th powers. The identity descends
to the exterior power. Applying Lemma~\ref{lem:one} to \(N=M^q\) now shows that \(g\)
is affine linear.

For each \(r\in\pi(Y)\) we have \(g(r)=r^q=r\). There are at least
two such \(r\), since we can choose two points of distinct projection
and append the same \(k-1\) further points to either one.
Thus \(g(z)=z\), and \(f\) divides the squarefree polynomial \(z^q-z\).
Every \(d_r\) equals 1. Equation~\eqref{eq:squeeze} gives
\(|\pi(Y)|=|Y|\), proving injectivity on \(Y\).
If two different points of \(X\) had the same projection, appending
the same \(k-1\) further points would contradict this injectivity.
\end{proof}

\section{Lifting the classification}\label{sec:lift}
Suppose \(2\le k\le l\), \(l\ge3\), \(p>W+1\) and \(|Y|=W+1\).
Because \(\pi\) is injective on \(X\), the image of \(Y\) equals
\(\rS k{\pi(X)}\). It has size \(W+1\). Apply the prime-field
classification with \(q\ge p>W+1\). For \(k\ge3\) this was proved in
Section~\ref{sec:rank}. For \(k=2\) we use the calculation in
Appendix~\ref{sec:pairs}.

\begin{lemma}\label{lem:pair}
An equality of sums of two distinct points on each side in \(\pi(X)\)
lifts to an equality in \(X\).
\end{lemma}
\begin{proof}
If the pairs meet, cancel their common point and use injectivity on
\(X\). Otherwise adjoin the same \(k-2\) points disjoint from the four
involved, possible since \(n-4\ge k-2\). Use injectivity on \(Y\)
and cancel the added sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If \(\pi(X)\) is a progression, label the points \(x_0,\ldots,x_{n-1}\)
of \(X\) in its order. For \(0\le i<j\le n-2\) and \(j-i\ge2\),
Lemma~\ref{lem:pair} gives \(x_{i+1}+x_j=x_i+x_{j+1}\).
Put \(\Delta_i=x_{i+1}-x_i\). Then \(\Delta_i=\Delta_0\) for
\(2\le i\le n-2\), and \(\Delta_1=\Delta_3\) since \(n\ge5\).
Thus \(X\) is a progression.

Otherwise \(q=W+2\in\{11,17\}\), forcing \(p=q\).
Label the points by their corresponding \emph{residues} in \(E_q\)
under an affine parametrization of the projected set. Translate so
\(x_0=0\) and put \(e=x_1\ne0\). We spell out the relations in the
original group, where division by \(q\) would be invalid.

For \(q=11\), Lemma~\ref{lem:pair} gives the relations
\[
 x_5=e+x_4,\qquad e+x_5=x_2+x_4,\qquad
 x_7=x_2+x_5,\qquad x_2+x_7=x_4+x_5,\qquad e=x_5+x_7 .
\]
They give in turn \(x_2=2e,\ x_4=2x_2,\ x_5=5e,\ x_7=7e\)
and \(11e=0\).

For \(q=17\), use
\begin{gather*}
 x_{13}=e+x_{12},\qquad x_{14}=e+x_{13}=x_2+x_{12},
 \qquad x_{12}=x_2+x_{10},\\
 e+x_4=x_{10}+x_{12},\qquad x_{10}=x_{13}+x_{14},
 \qquad e=x_4+x_{14}.
\end{gather*}
These give \(x_2=2e\) and \(x_{10}=-7e\), hence
\(x_{12}=-5e,\ x_{13}=-4e,\ x_{14}=-3e,\ x_4=-13e\).
The final relation gives \(17e=0\). In either case \(e\) has order
exactly \(q\), and \(x_i=ie\) for every label. Restoring the translation
gives the claimed embedding.

Conversely the step of a progression has order at least \(p>W+1\).
The index sums run through an interval of length \(W+1\) as in
Lemma~\ref{lem:recover}, without collisions modulo the order of the
step. The two exceptional patterns attain equality by the finite
calculation and injectivity of the embedding. Translations and
complementation of the number of summands preserve cardinality.
\end{proof}

\section{Counting the equality cases}\label{sec:count}
Let \(N=|G|\) and \(G[p]=\{d\in G:pd=0\}\). The classification counts
actual subsets, including their translates, for each fixed number of summands.

\begin{cor}\label{cor:count}
Suppose \(2\le h\le n-2\) and \(p>W+1\). Let \(M_G(n,h)\)
be the number of \(n\)-subsets \(X\) of \(G\) with
\(\lvert\rS hX\rvert=W+1\). Then
\[
 M_G(4,2)=N\binom{(N-1)/2}{2}.
\]
For \(n\ge5\) we have
\[
 M_G(n,h)=\frac{N(N-1)}2+
 \begin{cases}
 \displaystyle\frac{2N(|G[p]|-1)}{p-1},
     &(p,k,l)=(11,3,3)\ \mathrm{or}\ (17,3,5),\\[4pt]
 0,&\mathrm{otherwise}.
 \end{cases}
\]
\end{cor}
\begin{proof}
When \(n=4\), fix a pair sum \(c\in G\). The involution \(x\mapsto c-x\)
has one fixed point, since \(N\) is odd. Its \((N-1)/2\) two-element
orbits give disjoint pairs. The union of any two is a parallelogram,
and all parallelograms arise this way by Corollary~\ref{cor:full}.
The total of the four elements is \(2c\), which determines \(c\)
uniquely. Thus no four-set is counted twice.

For \(n\ge5\), we have \(l\ge3\) and \(p\ge n+2\).
There are \(N(N-1)\) choices for the initial term and nonzero step of a
progression. Each set occurs twice, by reversal. To see that these are
the only representations, suppose a set with step \(d\) also has step
\(e\). Subtract two consecutive terms of the latter representation and
reverse that representation if necessary to get \(e=ud\), \(1\le u<n\).
If \(u\ge2\), adding \(e\) to the points at indices \(n-u,n-u+1\)
in the first representation gives the two outside indices \(n,n+1\),
since \(d\) has order at least \(n+2\). Only the final point of a
progression with step \(e\) can leave the set upon adding \(e\).
Hence \(u=1\). For a fixed step the initial term is the unique point
without a predecessor.

For an exceptional triple, let \(E\) be the corresponding residue set
\(E_{11}\) or \(E_{17}\) of Section~\ref{sec:finite}. It contains
\(0,1\). Write its copies as \(a+Ed\) with \(a\in G\) and
\(0\ne d\in G[p]\). If \(a+Ed=b+Ee\), then both \(b\) and \(b+e\)
lie in \(a+\langle d\rangle\). Consequently \(b=a+ud\) and \(e=vd\)
for unique \(u,v\in\F_p\), \(v\ne0\). The equality is then equivalent
to \(u+vE=E\). Conversely every such pair gives a representation.
To compute the stabilizer, conjugate by the affine map taking
\(B_p\) to \(E\). The sum of \(B_p\) is zero, since multiplication
by a nonidentity square permutes it. Hence any affine map preserving
\(B_p\) has zero translation part, as \(0<|B_p|<p\). Its multiplier
can be any nonzero square and nothing else. This gives exactly
\((p-1)/2\) representations. The same pullback of two consecutive terms would turn any
progression representation of a copy into one of \(E\), excluded by the
finite classification. This accounts for the additional term without
overlap.
\end{proof}

For example, the two groups of order \(121\) have \(7260\) six-term
progressions each. They have different numbers of exceptional
sets, because the sizes of their \(11\)-torsion subgroups are \(11\)
and \(121\), respectively. In particular,
\[
 M_{\Z/121\Z}(6,3)=7260+242=7502,\qquad
 M_{(\Z/11\Z)^2}(6,3)=7260+2904=10164.
\]

\section{Maximum sets avoiding a zero sum}\label{sec:zeros}
Bajnok and Edwards \cite[Theorem 1]{BE} give
\(h+\lfloor(p-2)/h\rfloor\) as the maximum size of a subset of
\(\F_p\) with no zero sum of \(h\) distinct members, for \(1\le h<p\).
When the division is exact, the inverse theorem determines all the
maximizers. We prove maximality using only the strict range.

\begin{cor}\label{cor:zero}
Suppose \(p\) is prime and \(p-2=ht\) with \(h,t\) positive integers.
Put \(n=h+t\) and \(k=\min(h,t)\). The maximum size of a set
\(X\subseteq\F_p\) with \(0\notin\rS hX\) is \(n\).
If \(k=1\), the unique maximum set is \(\F_p^\times\).
Otherwise all maximum sets are the centered progressions
\[
   \{(i-(n-1)/2)d:0\le i<n\},\qquad d\in\F_p^\times,
\]
together with the nonzero dilates of \(B_p\) for
\((p,h)=(11,3),(17,3),(17,5)\). There are \((p-1)/2\)
distinct centered progressions and, in the three indicated cases,
two further sets.
\end{cor}

\begin{proof}
We first classify avoiding sets of size \(n\), beginning with \(h\le t\).
If \(h=1\), the unique set of this size omitting zero is
\(\F_p^\times\), whose elements sum to zero. Otherwise \(h\ge3\),
since \(p-2\) is odd. We have \(W+1=p-1\), so avoiding zero forces
equality by Proposition~\ref{prop:projection}. Apply Theorem~\ref{thm:main}.
The restricted sumset of a progression centered at \(c\) is symmetric
about \(hc\). Its unique missing value must be fixed by that reflection.
The missing value is therefore \(hc\), which is zero precisely for
\(c=0\). Opposite steps give the same centered progression, and the
argument of Corollary~\ref{cor:count} excludes any other repetitions.

For an exceptional pattern the missing value is already zero, so
\(aB_p+b\) with \(a\ne0\) avoids zero exactly when \(hb=0\), or
equivalently \(b=0\). Dilations give two sets, according as \(a\)
is a square or a nonsquare. Neither is a progression. All sets listed
so far have total sum zero.

Now let \(t<h\) and write \(S=\sum_{x\in X}x\). If \(X\) avoids zero
for \(h\) summands, it avoids \(S\) for \(t\) summands. Thus \(X-b\)
with \(b=S/t\) avoids zero for \(t\) summands. By the preceding case
its total is zero, so \(0=S-(h+t)b=-hb\). Hence \(b=0\).
Conversely every set on the list for \(t\) summands has total zero,
so complementation gives the required avoidance for \(h\) summands.

If a larger avoiding set existed, choose \(n+1\) of its elements.
Deleting any one of them would leave a set on the list, of sum zero.
Each deleted element would then equal the sum of all \(n+1\) elements,
contradicting distinctness.
\end{proof}

In particular, for \(p\ge11\), \(p\equiv2\pmod3\), the largest sets
avoiding a three-term zero sum have size \((p+7)/3\). Centered
progressions exhaust them for every such \(p>17\).

\appendix
\section{Two summands}\label{sec:pairs}
We finish the proof of Corollary~\ref{cor:full} by deriving the known
two-summand case \cite{Kar} with the same operators. First suppose
\(n\ge5\), \(k=2\), \(W=2(n-2)\) and \(q>W+1\) prime. Since \(q\)
is odd, \(2n-2<q\).

\begin{lemma}\label{lem:pairs}
The two columns in \eqref{eq:columns} are independent for
\(3\le d\le n\) when \(k=2\) and \(n\ge5\).
\end{lemma}
\begin{proof}
Put \(s=d-1\) and \(H_m(i,j)=m!(j-i)/(i!j!)\).
The proof of \eqref{eq:minor} works unchanged for \(k=2\).
Use oriented coordinates, reversing the sign if \(i,j\) are reversed
and taking the value zero if they coincide. For \(0\le i,j<n\) and
\(i+j+d=2n-2\), formula~\eqref{eq:minor} becomes
\[
 x_{ij}=H_{W-s}(i,j),\qquad
 y_{ij}=H_{W+1}(i+d,j)+H_{W+1}(i,j+d).
\]
Indeed if \(i<n-d\), the index constraint forces \(i+d=j=n-1\),
so the omitted term is zero. The other omission works the same way.
All factorial arguments are at most \(2n-2\).

Suppose \(\alpha x+\beta y=0\). Take \(i=n-1-d+u,\ j=n-1-u\),
and set
\[
 A_u=\frac{(n-1-u)!}{(n-1+d-u)!},\quad
 B_u=\frac{(n-1-d+u)!}{(n-1+u)!},\quad
 T=2(W+1)!\beta,\quad C=-(W-s)!\alpha.
\]
After multiplication by \(i!j!\), the coordinate equation reads
\begin{equation}\label{eq:pairrow}
 (d-u)T A_u-uT B_u-(d-2u)C=0 .
\end{equation}
We use
\[
 \frac{A_{u+1}}{A_u}=\frac{n-1+d-u}{n-1-u},\qquad
 \frac{B_{u+1}}{B_u}=\frac{n-d+u}{n+u}.
\]

\begin{samepage}
If \(d<n\), take \(u=0,1,2\) and put \(U=TA_0,\ V=TB_1\).
The first row gives \(C=U\). Clearing denominators in the next
two rows gives
\begin{align*}
 E_1&=[n-1+d(d-1)]U-(n-1)V=0,\\
 E_2&=\big[(d-2)(n+d-1)(n+d-2)(n+1)\\
    &\hspace{2.4em}-(d-4)(n-1)(n-2)(n+1)\big]U\\
    &\quad-2(n-d+1)(n-1)(n-2)V=0 .
\end{align*}
But
\[
 E_2-2(n-d+1)(n-2)E_1=3d(d-2)(d+1)(n-1)U,
\]
so \(U=0\).
\end{samepage}

If \(d=n\), take \(u=1,2,3\) and put \(U=TA_1,\ V=TB_1\).
The matrix of \eqref{eq:pairrow} in \(U,V,C\) is
\[
 \begin{pmatrix}
 n-1&-1&2-n\\
 2(n-1)&-2/(n+1)&4-n\\
 (2n-2)(2n-3)/(n-2)&-6/((n+1)(n+2))&6-n
 \end{pmatrix}.
\]
Its determinant is \(2n^2(n-4)(n-1)/((n-2)(n+2))\ne0\).
The elimination requires no independence of the auxiliary quantities
\(U,V\). Reversed and diagonal coordinates give valid equations in
both cases. For instance,
when \(n=d=6\) the third row just expresses an identity between
\(TA_1\) and \(TB_1\). In both cases \(T=C=0\), hence
\(\alpha=\beta=0\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:full}]
Only \(k=2\) remains after Theorem~\ref{thm:main}.
For \(n\ge5\), Lemmas~\ref{lem:recover} and \ref{lem:pairs} give
the progression conclusion in prime order. Proposition~\ref{prop:projection}
and the progression argument in Section~\ref{sec:lift} lift it to \(G\).
Conversely every progression gives equality.

For \(n=4\) the six pairs give exactly five sums if and only if two
pairs have the same sum. Indeed, pairs with equal sum must be disjoint,
and two different equalities between opposite pairs would imply
\(2x=2y\) for different elements \(x,y\), impossible since \(p>5\).
One such equality is equivalent to the parallelogram description.
\end{proof}

\section*{Verification and provenance}
The Lean development proves Theorem~\ref{thm:main},
Corollaries~\ref{cor:full}, \ref{cor:count} and~\ref{cor:zero}, and
the strict-range lower bound. The accompanying guide links each result to
its formal statement. The axiom dependencies of these results are
limited to propositional extensionality, choice and quotient soundness.

Lean uses weighted coefficient arrays for the polynomials in
Section~\ref{sec:rank}. For Lemma~\ref{lem:multiplicity} it shows that
\(f\) divides the polynomial with one factor for each member of \(Y\)
at its projected value. Equality of degrees then identifies the two.
Lean verifies Table~\ref{tab:dual} and computes the entries of
Table~\ref{tab:minors} by iterating the shift and its first variation.
Python independently checks the determinants using rational arithmetic
and \eqref{eq:minor}. Both check the exceptional families. The formal
proofs exclude the introductory comparison by rectification and make
no claim about priority.

OpenAI Codex agents developed the arguments, searched the literature,
wrote the manuscript and verification code, formalized the results in
Lean and conducted the internal checks. The human project lead set
the research goals and requested verification. No human authorship or
independent human verification of the mathematics is claimed.

\end{document}